\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,geometry,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue}
\newcommand{\wsat}{\operatorname{wsat}}
\newcommand{\HH}{\mathcal H}
\newcommand{\Ftwo}{\mathbb F_2}

\newcommand{\file}[1]{\nolinkurl{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{Hamilton-cycle weak saturation in a two-parameter family of grids\\
\large Version 1}
\author{Robert Barritz\\\small Prepared with substantive AI assistance}
\date{19 October 2026}
\begin{document}
\maketitle

\begin{abstract}
We give a constructive proof that
$\wsat(P_R\square P_n,C_{Rn})=Rn+3$ for every even $R\ge26$ and every odd
$n\ge15$. The two dimensions vary independently. A finite Hamilton
restoration order in a $26\times15$ grid supplies the base. Nineteen exact
column-word transitions enlarge its width, while a compatible sequence of
row-word transitions enlarges its height. At the intersection of the two
operations, complementary edge indicators preserve the spanning path
matching, including newly created ports; decorated graph words prove
availability at every stage. Four face-coordinate constraints give the
matching lower bound. The ordered restoration witnesses supply an explicit
basis of the binary Hamilton-cycle span of size $(R-1)(n-1)-4$; the dimension
formula itself also follows from Yan's earlier signing characterization.

The result is established under AIM-R v2.4.2 by kernel-checked finite
dependencies and general arguments. AI assistance and the verification
scope are documented in the support record.
\end{abstract}

\section{The result and its proof architecture}
The path $P_s$ has $s$ vertices. Let $G_{R,n}=P_R\square P_n$ have vertices
$(r,c)$, $0\le r<R$, $0\le c<n$, and unit horizontal and vertical edges.
Put
\[
 N=Rn,\qquad M=2Rn-R-n,\qquad F=(R-1)(n-1).
\]
A seed $S\subseteq E(G_{R,n})$ is weakly saturated for $C_N$ if its missing
edges have an order $e_1,\ldots,e_t$ such that $e_i$ belongs to a simple
spanning cycle whose other edges are in $S\cup\{e_1,\ldots,e_{i-1}\}$.
The weak-saturation number is the minimum size of such a seed. Our seed is
connected and initially Hamilton-free, as well as meeting that minimum.

\begin{theorem}\label{thm:main}
For every even integer $R\ge26$ and every odd integer $n\ge15$,
\[
 \wsat(G_{R,n},C_{Rn})=Rn+3.
\]
The construction provides $(R-1)(n-1)-4$ explicit ordered Hamilton witnesses
forming a basis of the binary span of the Hamilton cycles of $G_{R,n}$.
\end{theorem}

Morrison, Noel and Scott studied grid-cycle weak saturation and posed the
longer-cycle question \cite{mns}. The Hamilton case requires every witness
to visit every vertex, so a tree construction for shorter proper cycles
does not settle it. The present contribution is a complete constructive
upper bound in a family with two independently variable dimensions.
The span formula is not claimed as a new general dimension theorem; its
relation to Yan's work is explained in Section~\ref{sec:lower}.

Write $R=26+2k$, $n=15+2m$, with $k,m\ge0$. The proof first enlarges the
width of a finite base, then proves that its height mechanism survives
every such enlargement. The latter step needs both geometric path matching
and exact edge-state identities. It is not inferred by combining two
unexamined one-parameter constructions.

The finite graph-witness premises consist of the 346 witnesses of
\file{source/G26X15.json} and two additional witnesses, records 103 and
104 of \file{source/H28X15_PREFIX105.json}. All indices are zero based.
The first 103 witnesses of H are checked to be exact two-row lifts of the
first 103 G witnesses. Thus there are 348 nonredundant templates, although
replaying the two source files checks 451 overlapping records.
No previously stated universal width-15 theorem is a premise.

The mathematical supplement identifies these exact data, the column
schedule and route tables, and the finite contract in
\file{SUPPORT_MAP.json}. It includes the plaintext proof
\file{PROOF.md}, source files, independently written checkers and literal
certificates. The universal reasoning is given here; sampled rectangles
alone do not establish either quantifier. No optimizer or path search is
needed to verify the finite premises or to construct the resulting family.

\section{Face constraints, lower bound and attribution}\label{sec:lower}
Boundaries of the bounded unit faces form a basis of the grid's binary
cycle space. For a simple cycle, its face-coordinate vector indicates its
interior unit squares. A Hamilton cycle contains both edges incident to
each grid corner. Since its interior lies inside the grid rectangle, all
four corner faces are enclosed. Their coordinates are therefore all one.

The area of its interior is $N/2-1$. For completeness, let $A$ be the
number of interior unit squares and $I$ the number of internal square
edges. Every grid vertex is on the Hamilton boundary, so there is no
interior lattice vertex. Euler's equation for the disk formed by these
squares gives $A-I=1$. Square-edge incidence gives $4A=N+2I$; eliminating
$I$ proves the asserted area.

Denote the four corner coordinates by $x_{NW},x_{NE},x_{SW},x_{SE}$ and
put $\epsilon=(N/2-1)\bmod2$. Every Hamilton face vector satisfies
\[
 x_{NW}+x_{NE}=x_{NW}+x_{SW}=x_{NW}+x_{SE}=0,
 \qquad \sum_f x_f+\epsilon x_{NW}=0.                 \tag{1}
\]
The first three functionals are independent and supported on the corners.
The fourth has coefficient one on a noncorner face, hence is independent
of them. Distinct corner faces and noncorner faces exist throughout the
stated domain. Consequently
\[
 \dim_{\Ftwo}\HH_{R,n}\le F-4.                      \tag{2}
\]
The coefficient $\epsilon$ is parity dependent. In particular, the proof
does not assume a uniform even-area identity as $R$ changes.

\begin{lemma}[Ordered-witness triangularity]\label{lem:triangular}
The Hamilton witnesses of any legal restoration order are linearly
independent over $\Ftwo$.
\end{lemma}
\begin{proof}
Restrict their edge vectors to the ordered restored-edge coordinates.
Witness $i$ contains $e_i$ and contains no $e_j$ with $j>i$, because such
an edge is still missing at step $i$. The square restriction matrix is
triangular with diagonal one. Hence its rows, and the full witness vectors,
are independent.
\end{proof}
If the seed has $s$ edges, (2) and Lemma~\ref{lem:triangular} imply
$M-s\le F-4$, or $s\ge Rn+3$. A complete order attaining this seed size
will have exactly $F-4$ independent Hamilton witnesses and prove equality
in (2).

The dimension overlaps an inference from Yan's Theorem 2.9 \cite{yan},
whose rectangular-grid hypotheses include one even side and both sides
greater than three. That theorem characterizes face signings constant on
all Hamilton cycles. In binary face coordinates, the annihilator of
pairwise Hamilton differences has dimension five: four corner signs and
one common noncorner sign. Thus the difference span has dimension $F-5$;
one Hamilton vector, with a corner coordinate one, increases it to $F-4$.
This is an inference from the signing characterization, not a claimed
new dimension result here. Our elementary upper bound and explicit ordered
basis do not require Yan's theorem as a premise.

\section{Spanning path substitution and graph words}\label{sec:substitution}
Write
\[
 h(r,c)=\{(r,c),(r,c+1)\},\qquad
 v(r,c)=\{(r,c),(r+1,c)\}.
\]
A row cut $t$ is between rows $t$ and $t+1$; a column cut $c$ is between
columns $c$ and $c+1$. Inserting $q$ row pairs fixes rows at most $t$ and
translates rows greater than $t$ by $2q$; the column convention is the
same. Crossing edges are replaced by specified paths, rather than merely
translated. In particular, an edge lying in row $t$ or column $c$ is fixed
in that coordinate.

An \emph{identity path cover} at a cut is a disjoint union of paths
covering every inserted vertex, with one path joining the two matching
terminals replacing each old crossing edge. Its components must have the
prescribed endpoints, with no unvisited vertex or isolated closed cycle.

\begin{lemma}[Spanning path substitution]\label{lem:substitution}
Replace the cut edges of a spanning Hamilton cycle by an identity path
cover through new vertices. The result is a spanning Hamilton cycle.
If the replacement paths and their attachments are available, the translated
old support edges are available, and the target does not cross the cut,
the translated target remains the sole missing edge.
\end{lemma}
\begin{proof}
Old vertices keep their degrees; every inserted vertex has degree two.
Contracting the inserted paths recovers the connected original cycle.
Thus the enlarged degree-two graph is connected and spanning. Translation
is injective on the noncrossing old edges; together with the stated
availability hypotheses, this proves the missing-edge assertion. Concatenating identity covers allows any number of inserted
copies, including zero.
\end{proof}

For a graph with $R$ rows, its \emph{column word} is the sequence
$(v_c,h_c)$. Here $v_c$ is the $(R-1)$-bit mask of vertical edges in column
$c$, and $h_c$ is the $R$-bit mask of horizontal edges crossing to column
$c+1$. The final $h_c$ is zero. A \emph{row word} similarly records a
horizontal mask and a downward vertical mask for each row. These words
encode edge sets exactly.

Put $T_R=2^R-1$ and
\[
 C_R(\mu)=((\mu,T_R),(\mu,T_R)).                    \tag{3}
\]
Inserting copies of this two-column word after a column with horizontal
mask $T_R$ gives full horizontal rails and vertical mask $\mu$ in every
new column. A Hamilton witness uses its own identity path cover within
that graph. The available graph may have cycles; the selected cover must
still have only the required path components.

\begin{lemma}[Exact word pumping]\label{lem:wordpump}
Let a legal finite source block transform $pPs$ to $pQs$, where $p,s$
are whole unchanged word segments. Suppose its witnesses lift through
available left strip $X$ and right strip $Y$. If $QY=XP$, then for $b\ge1$
\[
 pX^aPY^bs\ \longrightarrow\ pX^aQY^bs
       =pX^{a+1}PY^{b-1}s.                         \tag{4}
\]
If instead $XQ=PY$, the reverse transfer decreases $a$ and increases $b$.
\end{lemma}
\begin{proof}
The first transition is the lifted source block, legal by
Lemma~\ref{lem:substitution} and edge availability. The equality is an
equality of finite words, hence of the complete graph state. Iterate the
identity while a copy remains on the outgoing side, then execute the
source block once in its final position. The last iteration requires no
limit or further unprocessed copy.
\end{proof}
The unchanged segments $p,s$ need not be complete grid regions. Exact
word equality, not saturation of the exterior or equality of edge counts,
is the hypothesis. An insertion can also move past a run of identical
letters $(\mu,T_R)$; the power of that letter commutes with the run. The
construction checks every relocation used below.

\section{The finite column contract and width induction}\label{sec:width}
Let $G_i$ be the graph of the $26\times15$ source after $i$ restorations,
so $G_0$ is the seed and $G_{346}$ is full. For a half-open interval
$[i,j)$, the following table gives its original column cuts, incoming and
outgoing vertical masks, and direction in (4). Direction F means
$QY=XP$; direction R means $XQ=PY$.

\begin{center}\small
\begin{tabular}{rrrrl}\toprule
Source interval & Cuts & Before $\mu$ & After $\mu$ & Direction\\\midrule
$[15,17)$ & $6,10$ & $0$ & $2$ & F\\
$[25,33)$ & $3,7$ & $2$ & $31$ & F\\
$[78,82)$ & $3,6$ & $31$ & $127$ & R\\
$[111,113)$ & $6,10$ & $127$ & $255$ & F\\
$[125,127)$ & $3,5$ & $255$ & $511$ & R\\
$[135,137)$ & $6,10$ & $511$ & $1023$ & F\\
$[149,151)$ & $3,5$ & $1023$ & $2047$ & R\\
$[159,161)$ & $6,10$ & $2047$ & $4095$ & F\\
$[173,175)$ & $3,5$ & $4095$ & $8191$ & R\\
$[183,185)$ & $6,10$ & $8191$ & $16383$ & F\\
$[197,199)$ & $3,5$ & $16383$ & $32767$ & R\\
$[207,209)$ & $6,10$ & $32767$ & $65535$ & F\\
$[221,223)$ & $3,5$ & $65535$ & $131071$ & R\\
$[231,233)$ & $6,10$ & $131071$ & $262143$ & F\\
$[245,247)$ & $3,5$ & $262143$ & $524287$ & R\\
$[255,257)$ & $6,10$ & $524287$ & $1048575$ & F\\
$[269,271)$ & $3,5$ & $1048575$ & $2097151$ & R\\
$[283,287)$ & $4,10$ & $2097151$ & $8388607$ & F\\
$[315,319)$ & $1,5$ & $8388607$ & $33554431$ & R\\\bottomrule
\end{tabular}
\end{center}
The masks in this table are decimal. Other displayed graph masks below
are hexadecimal. All unlisted records are lifted once using their
individual cuts and masks in \file{COLUMN_SCHEDULE.json}.

The finite contract for this table requires the actual source pre/post
words, unchanged prefixes and suffixes, exact pumping identities, available
attachments, a noncrossing target and a spanning identity cover for each
used witness/cut pair. It also requires exact relocation to the next
specified cut. These are finite edge-set and path-component statements.
They are fully specified by \file{COLUMN_SCHEDULE.json} and
\file{COLUMN_ROUTES.json}, rather than by an unsuccessful route search.

The masks increase from zero to $2^{25}-1$. The total of the nineteen
interval lengths is 50, and each length is twice the increase of the
mask's population count. Execute each block $m+1$ times, with $m$ extra
column pairs distributed across its two cuts as in (4). By induction over
the source schedule, every target is missing when used and every other
witness edge is present. Exact pre/post words give the required input
graph for the next interval.

Initially insert $m$ copies of $C_{26}(0)$ after column 3. The source cut
has all 26 horizontal edges. Their subdivision covers all new vertices,
preserves seed connectivity and adds 52 seed edges per column pair. The
degree-one corner of the source seed is unchanged. At the end the source
graph and the insertion mask are both full. Thus the resulting order,
denoted $G^{(m)}$, saturates a $26\times(15+2m)$ grid, with
\[
 |S(G^{(m)})|=393+52m,\qquad
 |\operatorname{order}(G^{(m)})|=346+50m.            \tag{5}
\]
There is no extrapolation from separate finite widths in this argument.

Let $H_i$ be the graph of the $28\times15$ auxiliary source after $i$
restorations, for $0\le i\le105$. Apply the first three width loops to
its first 103 records. Lift its last two records at column cut 3 with
mask 127. This gives an auxiliary prefix $H^{(m)}$ of length $105+14m$;
it is not asserted to be a complete saturation order. Only its two final
records are additional witness premises.

The final eight-stage order uses 396 G column interfaces and the two
interfaces of H records 103--104. These 398 interfaces use 105 distinct
pinned covers, including the G seed subdivision cover. The supplied
contract also checks the full auxiliary H prefix: its checked domain
contains 396 G and 119 H interfaces, with 114 distinct covers including
both source seed covers. These are finite template conditions, rather
than independent grid cases. A cover is checked by traversing its
components and endpoints; vertex degrees alone would admit a disconnected
degree-two impostor.

\section{Crossing the two insertion directions}\label{sec:crossing}
The three base two-row height covers at width 15 have the following
ports and masks. Horizontal masks apply in both rows; the vertical mask
is internal to the tile.
\begin{center}
\begin{tabular}{lll}\toprule
Ports & Horizontal mask & Internal vertical mask\\\midrule
$\{0,1,2,3,13,14\}$ & \texttt{ff8} & \texttt{7007}\\
$\{0,1,11,12,13,14\}$ & \texttt{7fc} & \texttt{7007}\\
$\{0,1,11,14\}$ & \texttt{37fc} & \texttt{1007}\\\bottomrule
\end{tabular}
\end{center}
They are literal identity path covers. In the first, columns $0,1,2,13,14$
are straight vertical paths; the remaining path runs from top column 3
to 12, down, and back to bottom column 3. In the second, columns
$0,1,12,13,14$ are straight paths and the longer path joins the two ports
at 11 via column 2. In the third, columns 0 and 1 are straight paths;
the other paths join the ports at 11 via column 2 and at 14 via column 12.
These descriptions, or the masks directly, show disjointness and complete
coverage of the 30 tile vertices.

\begin{lemma}[Prescribed crossing substitution]\label{lem:crossing}
Consider a row insertion cut $t$ and a column insertion cut $c$ in one
finite source witness. Let $a$ indicate its height tile's horizontal edge
at $c$ in either row, and let $b$ indicate its width tile's vertical edge
at $t$ in either column. Suppose the two indicators agree within each
tile, and $a+b=1$. The following prescribed operations give an identity
height cover after any number of column insertions:
\begin{enumerate}
\item If $a=1,b=0$, subdivide both horizontal tile edges through the new
      columns. No new height ports are introduced.
\item If $a=0,b=1$, translate the old height tile and add a separate vertical
      identity path in each new column. These are exactly the new height
      ports of the widened witness.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case the two horizontal chains cover every inserted vertex
and retain the previous endpoint matching. In the second case the old
paths remain disjoint and the new vertical paths use disjoint columns,
each with matching top and bottom endpoints. The resulting paths cover
every tile vertex, including those in the new columns. Concatenation gives
any number of column pairs. For two cuts, process the left one first; it
only translates the right cut and leaves its original indicator unchanged.
\end{proof}
The lemma is about these prescribed transformations. It does not prove
that a different routing is impossible when $a+b\ne1$. In its second case
the enlarged cover has new ports, so the proof does not assume that the
three original port sets exhaust all wider witnesses.

Availability is a further condition. For a Z or U strip defined below,
the relevant original width cut is within columns 3 through 11 of its
horizontal run and the width mask's $t$-bit is zero. The extension
therefore uses available horizontal edges and no unavailable new vertical
edge. For a D or $F_*$ strip the cut is within columns 1 through 13.
Its full horizontal chains support the subdivision branch when $a=1,b=0$;
its full internal vertical edges ($\eta=1$) support the new-port branch
when $a=0,b=1$. The D uses include both branches; the prescribed $F_*$
uses take the latter. Both boundary attachments and translated old tile
edges must also be present.
These same ranges also make every width move exact after height
insertion: the strip-row part of each crossed column letter equals
that of the inserted column. For Z and U it consists of two full
horizontal chains with no internal vertical edge ($\eta=0$); for D
and $F_*$ both chains and the internal vertical edges are full
($\eta=1$). Copies therefore commute across those columns as an
identity of the entire enlarged graph word, including its strip rows.

The finite contract checks all 426 required G crossings and the four
additional crossings for the two final H witnesses, 430 in total. It
checks symmetry, $a+b=1$, the stated containment and availability predicates,
and that the target avoids the insertion cuts. By
Lemma~\ref{lem:crossing}, every required height cover therefore exists in
every $G^{(m)}$ stage and in the two auxiliary $H^{(m)}$ witnesses. This is
the geometric step that makes the height parameter independent of $m$.

\section{Decorated row words and exact stage states}\label{sec:decoration}
Path matching does not alone identify the graph state at the next stage.
For this purpose decorate each base row letter by one bit:
\[
 (H,V,\eta).
\]
Its interpretation at width $15+2m$ inserts $2m$ columns after column 3.
Horizontal bit 3 is replaced by the chain of bits $3,\ldots,3+2m$;
bits to its right are translated by $2m$. Vertical bits at columns at
most 3 stay fixed, those to its right are translated, and every inserted
column receives the vertical bit $\eta$. Every canonical boundary row
used here has horizontal bit 3 present. This interpretation applies
letter by letter and preserves concatenation, so any decorated word
identity remains exact for every $m$, including zero.

The width contract proves relocation to canonical column cut 3 at these
boundary states:
\begin{center}
\begin{tabular}{ll}\toprule
Base state & Inserted-column vertical mask\\\midrule
$G_0$ & $0$\\
$G_{103},G_{105}$ & $127$\\
$G_{248}$ & $2^{19}-1$\\
$G_{272}$ & $2^{21}-1$\\
$G_{328},G_{330},G_{346}$ & $2^{25}-1$\\
$H_0$ & $0$\\
$H_{103},H_{105}$ & $127$\\\bottomrule
\end{tabular}
\end{center}
The $r$th bit of this mask is the actual row decoration $\eta$. These
decorated words are exact boundary graphs obtained from the finite source
states, not guessed state formulas.

Define the two-row decorated strip words
\[
\begin{aligned}
 Z&=((\texttt{ff8},\texttt{7007},0),
      (\texttt{ff8},\texttt{600f},0)),\\
 U&=((\texttt{ffa},\texttt{7007},0),
      (\texttt{ffa},\texttt{600f},0)),\\
 D&=((\texttt{3ffe},\texttt{7fff},1))^2,\\
 F_*&=((\texttt{3fff},\texttt{7fff},1))^2.
\end{aligned}                                                        \tag{6}
\]
We use $F_*$ for this strip to distinguish it from the number of faces.
At width $n$, Z and U have horizontal bits $3,\ldots,n-4$; U additionally
has bit 1. Their internal vertical bits are
$\{0,1,2,n-3,n-2,n-1\}$ and their downward attachment bits are
$\{0,1,2,3,n-2,n-1\}$. D is complete except for the leftmost
horizontal edge in each of its two rows; $F_*$ is complete. In particular, D already contains
the right seam. The seed Z tile has an identity cover given by the first
tile in Section~\ref{sec:crossing}; inserting it preserves connectivity.

Let $d_*$ and $f_*$ be the single rows of D and $F_*$, respectively,
and put $p_*=(\texttt{1ffa},\texttt{600f},0)$. The finite source words
give the following three cores and identities:
\begin{center}\small
\begin{tabular}{llll}\toprule
Source operation & Pre-core P & Post-core Q & Identity\\\midrule
H records 103--104 & $UZ$ & $UU$ & $QZ=UP$\\
G records 248--271 & $d_*p_*U$ & $d_*d_*d_*p_*$ & $QU=DP$\\
G records 328--329 & $d_*d_*d_*f_*$ & $d_*f_*f_*f_*$ & $DQ=PF_*$\\\bottomrule
\end{tabular}
\end{center}
Whole decorated prefixes and suffixes are unchanged, and both insertion
attachments are checked. Each identity is an equality of edge states under
the width interpretation, not merely equality of numbers of added edges.

Let $E_X(W,t,q)$ mean inserting $q$ copies of strip word X after row $t$
in graph word W, using its specified attachment mask. Three further
finite word equalities are
\[
 H_0=E_Z(G_0,21,1),\qquad
 H_{103}=E_Z(G_{103},21,1),\qquad
 H_{105}=E_U(G_{103},19,1).                         \tag{7}
\]
There are two commuting-pair relocations: U past rows 20--21 of $G_{105}$,
and D past rows 16--17 of $G_{328}$. The finite contract checks the
decorated letters and attachment bits in both cases. Interpretation
proves the three bridges (7), the three core identities and the two
relocations simultaneously at every width $15+2m$.

\section{The complete two-parameter order}\label{sec:schedule}
The width schedule gives these exact boundaries in $G^{(m)}$:
\[
\begin{aligned}
 A&=103+14m,& B&=105+14m,\\
 C&=248+38m,& D_0&=272+42m,\\
 E&=328+50m,& F_0&=330+50m,\\
 L&=346+50m.
\end{aligned}                                                        \tag{8}
\]
None lies inside a repeated column block. The auxiliary $H^{(m)}$ has
B records, with its two additional activation records at A and A+1.

Start from $G^{(m)}_0$ and insert k seeded Z strips after row 21.
When two row cuts are listed, the first is an original cut and the second
is its original index shifted by twice the number of earlier inserted
strips. All source intervals are half open.

\begin{center}\small
\begin{tabular}{clp{5.4cm}l}\toprule
Stage & Source & Row-strip insertion & Additions\\\midrule
1 & G $[0,A)$ & Z at 21, k copies & $103+14m$\\
2 & H $[A,A+2)$ & U at 19, a; Z at 23, $k-1-a$;
                         $a=0,\ldots,k-1$ & $2k$\\
3 & G $[A,B)$ & U at 19, k copies & $2$\\
4 & G $[B,C)$ & U at 21, k copies & $143+24m$\\
5 & G $[C,D_0)$ & D at 17, a; U at 21, $k-a$;
                         $a=0,\ldots,k$ & $(24+4m)(k+1)$\\
6 & G $[D_0,E)$ & D at 17, k copies & $56+8m$\\
7 & G $[E,F_0)$ & D at 15, a; $F_*$ at 19, $k-a$;
                         $a=k,\ldots,0$ & $2(k+1)$\\
8 & G $[F_0,L)$ & $F_*$ at 19, k copies & $16$\\\bottomrule
\end{tabular}
\end{center}

We justify its transitions explicitly. Stage 1 is the lifted source
prefix, whose endpoint is $E_Z(G^{(m)}_A,21,k)$. For k>0 the first two
bridges in (7) identify this as the initial auxiliary activation state
with the remaining Z copies. Applying $QZ=UP$ moves one copy at a time
from the pending Z side to the activated U side. The final bridge in
(7) identifies the endpoint as $E_U(G^{(m)}_A,19,k)$, the starting graph
for stage 3. If k=0, stage 2 is empty and this identification is the
identity; no auxiliary witness is used.

Stage 3 executes its two G records and leaves $E_U(G^{(m)}_B,19,k)$.
The U relocation changes its insertion cut to 21, so stage 4 finishes at
$E_U(G^{(m)}_C,21,k)$. Stage 5 uses $QU=DP$. Its successive iterations
have a processed D copies and $k-a$ pending U copies. The last iteration
has a=k and no pending U copy; it still executes the source block once.
The endpoint is $E_D(G^{(m)}_{D_0},17,k)$.

Stage 6 reaches $E_D(G^{(m)}_E,17,k)$. The D relocation initializes
stage 7 at cut 15. Its reverse identity $DQ=PF_*$ successively moves
processed D copies to full $F_*$ copies, starting with a=k and ending
with a=0. That last iteration is a source block without incoming D
padding. Its endpoint is $E_{F_*}(G^{(m)}_{F_0},19,k)$. Stage 8 therefore
ends at
\[
 E_{F_*}(G^{(m)}_L,19,k),                          \tag{9}
\]
which is the full enlarged grid: both the terminal wide source and
$F_*$ are full.

Every source witness used in this schedule admits the required height
cover at width $15+2m$ by Section~\ref{sec:crossing}. Every state transition
is an exact interpreted decorated identity by Section~\ref{sec:decoration}.
Lemma~\ref{lem:substitution} then proves that each generated witness is
Hamiltonian and contains just the current missing target. The target
cannot silently become a seeded edge or an earlier target: the exact
pre-state has it missing and the source transition adds it. Thus both
geometric legality and chronological availability are maintained.

The two parameters are independent nonnegative integers. If k=0, stage 2
is empty and stages 5 and 7 execute their source block once. If m=0,
every column loop similarly executes its original source block once.
At the last iteration of each loop, zero remaining copies is a specified
state in (4), not a limiting case omitted from the construction. Two-cut
insertions use the shifted second cut, so padding at the first cut cannot
accidentally change the chosen source interface.

\section{Counts, completion and the ordered basis}
The base seed has 393 edges. Width insertion contributes 52m edges.
Each Z row pair contributes $2n=30+4m$ seed edges: its insertion subdivides
the present seed cut through all $2n$ new vertices, preserving connectivity.
The original degree-one corner is unchanged by both insertion directions.
Hence the enlarged seed remains Hamilton-free and has
\[
 393+52m+30k+4mk=(26+2k)(15+2m)+3=Rn+3.            \tag{10}
\]
Summing the eight stages gives
\[
 346+50m+28k+4mk=(R-1)(n-1)-4.                    \tag{11}
\]
The mixed term $4mk$ accounts for the intersection of the two inserted
bands. Each added row pair requires $2n-2$ restorations: two activation
moves, $2n-6$ interior/right-seam moves, and two left-seam moves. Each
added column pair requires $2R-2$ restorations. For comparison, the host
has $739+58k+102m+8mk$ edges, consistent with (10)--(11).

Completeness is the edge-set statement (9), not an inference from these
counts. It proves a weak-saturation order of the size claimed in
Theorem~\ref{thm:main}; Section~\ref{sec:lower} gives the matching lower
bound. Its (11) ordered witnesses are independent by
Lemma~\ref{lem:triangular} and attain the upper bound (2), so they form
the announced explicit basis. This argument applies to every specified
legal witness family with this exact target order, including the literal
cycles constructed above: its restored-edge restriction has diagonal one
and zero entries at all later targets.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
Theorem~\ref{thm:main} proves the ordinary Hamilton-cycle weak-saturation
value $Rn+3$ for independently chosen even $R\ge26$ and odd $n\ge15$.
The same construction supplies an ordered basis of the binary
Hamilton-cycle span of size $(R-1)(n-1)-4$. Transposition gives the
corresponding statements for the isomorphic rectangles. Connectedness
and initial Hamilton-freeness describe the exhibited optimal seed;
they are not restrictions on competing seeds in the minimum.

These are the complete theorem claims of this edition. Separate
even-width and smaller-threshold constructions have their own evidence
and scopes in separate research records; they are neither premises
of this proof nor silently incorporated into its quantifiers. Further
directions include unifying the distinct insertion mechanisms, reducing
the finite template bank and clarifying when a common geometric
interface supports several saturation constructions. The span dimension
overlaps Yan's earlier signing characterization as explained in
Section~\ref{sec:lower}; the contribution here includes an explicit basis
consisting of the witnesses of the attaining restoration order.

\paragraph{Proof dependencies and verification.}
Appendix~\ref{app:contract} specifies the complete finite dependency
contract. The kernel-checked proof constructs that contract from the
literal data and proves the arbitrary-copy substitutions, eight-stage
order, full terminal grid and exact count. Its closed conclusions have
only the printed parameter hypotheses. The ordinary weak-saturation and
Hamilton-span definitions are linked explicitly to the construction.

A fresh strict source build verifies the complete project, including the
finite contract and general proof. Separately written exact checks provide
complementary validation. The formal trust base is Lean 4.19.0, pinned
Mathlib dependencies and the standard axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. The supporting report
records the complete coverage, elaborated types, audit results and
reproduction routes.

\paragraph{AI assistance and assessment.}
AI systems materially contributed constructions, arguments, programs,
technical assessment, literature work and exposition. Robert Barritz
directed the research, selected its scope, commissioned checks and reviews,
and retains release and correction responsibility. Technical assessment
used AI review, separately written checks and kernel verification. The
supporting assurance record identifies the actual human and AI roles,
review exposure and methods. Specialist understandability was assessed
prospectively from the readable proof and statement map.

\begingroup
\emergencystretch=3em
\paragraph{Reproducibility and corrections.}
The companion archive \file{GRID_CYCLE_HAMILTON_PUBLIC_SUPPORT_V1.zip}
contains the exact source instances, deterministic constructor, checkers
and formal sources. Its Verification and Reproducibility Report, version 1,
records the complete fresh-source verification and portable reproduction
routes. No optimization solver or external AI service is needed for
verification. Routine execution and review records are subordinate to
the mathematical account. Original contributed material is offered under
CC0-1.0; third-party works and software retain their own rights.
Questions and possible corrections may be submitted through
\href{https://tally.so/r/XxVr7O}{the research feedback form}, identifying
the affected theorem and edition.
\par\endgroup

\paragraph{Research standard.}
Research preparation and assurance reporting follow AIM-R
v2.4.2~\cite{aimr}. The support record binds the completed proof coverage,
trust assumptions, actual assessment roles and release decision.
Mathematical status, review and public deposition remain distinct.

\appendix
\section{The finite dependency contract}\label{app:contract}
This appendix specifies what must be checked before the universal proof
can be applied. It separates positive finite premises from the induction
that propagates them to all k and m.

\begin{enumerate}
\item \textbf{Finite source legality.} The G seed is a connected
      393-edge subgraph of the $26\times15$ host with degree-one corner.
      Its 346 targets are distinct initially missing grid edges. Every
      ordered witness is a spanning connected simple cycle using its
      target and no other still-missing edge, and the final graph is full.
      H has the specified 105-record legal prefix. Its first 103 records
      equal the exact seeded Z lifts of G's first 103; only its final two
      witness records are additional templates.
\item \textbf{Column identities.} For every one of the nineteen G
      loops, reconstruct the actual before/after column words, check
      unchanged word segments, the indicated direction of the identity,
      the attachment masks and required relocation. Check the analogous
      first three H loops and all single-lift schedule entries. All
      restored targets avoid their prescribed insertion cuts.
\item \textbf{Column covers.} The 114 pinned two-column covers must
      span all inserted vertices, have the exact crossing terminals,
      join corresponding terminals, lie in the available strip and have
      no isolated cycle. Check all 396 G and 119 H interfaces in the
      full supplied contract, including both source seed covers. The final
      order uses all 396 G interfaces and only those of H records
      103--104, involving 105 distinct covers; the remaining checks
      support the full auxiliary replay. Exact used sets, rather than
      cardinalities alone, establish this coverage.
\item \textbf{Height and crossing predicates.} Check the three literal
      base covers of Section~\ref{sec:crossing}, all 376 inherited height
      interface uses, and all 426 G plus four H crossing uses. For each
      crossing, check symmetric indicators, $a+b=1$, the available strip
      containment/attachments and the noncrossing target. Newly created
      vertical identity paths must be included when b=1.
\item \textbf{Formal boundaries.} Check (8), including that none of its
      boundaries splits a column loop, and the canonical cut-3 mask table
      of Section~\ref{sec:decoration}. Reconstruct each row decoration
      from that mask; do not infer decorations merely from observed
      counts at selected widths.
\item \textbf{Decorated height identities.} Check the three printed P/Q
      cores, whole unchanged word segments and attachments, the three
      bridges (7), both commuting-pair relocations and final full state.
      These are decorated word equalities prior to interpretation.
\end{enumerate}

The data are in \file{source/G26X15.json},
\file{source/H28X15_PREFIX105.json}, \file{COLUMN_SCHEDULE.json} and
\file{COLUMN_ROUTES.json}. The source auditor is \file{audit_theorem.py};
the separately written receiving implementation is
\file{independent_contract_check.py}. Literal certificate checkers are
identified separately in the supplement. Their mathematical roles and
the independently checked coverage above are recorded in
\file{SUPPORT_MAP.json} and the replay-scope record. Source hashes,
reproduction instructions and retained exact execution records are part
of the versioned supplement, rather than substitute mathematical assumptions.

A separately discovered $26\times17$ Hamilton order is corroborating
finite data, not an input to the universal proof. The seven larger
generated examples test implementation of the complete construction.
Neither those examples nor any historical negative-search census supplies
an unbounded quantifier or a claim of complete Hamilton enumeration.

\end{document}